\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[a4paper,hmargin=27mm,top=26mm,bottom=28mm,
            headheight=14pt,headsep=13pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{mathpazo,tgpagella}

\usepackage{microtype}
\usepackage{booktabs,xcolor,graphicx,tikz,fancyhdr,titlesec}
\usepackage[font=small,labelfont=sc,labelsep=period,margin=5mm]{caption}
\usepackage{hyperref}
\definecolor{ink}{gray}{0.08}
\definecolor{secondary}{gray}{0.34}
\hypersetup{hidelinks,
 pdfauthor={Yimin Lu and Xuzhihan Ding},pdftitle={An exponential lower bound on the approximate stabilizer rank of T-state powers},
 pdfsubject={A conditional lower bound from arithmetic tensor geometry}}

\titleformat{\section}[block]{\normalfont\large\scshape\filcenter}
  {\thesection.}{.55em}{}
\titlespacing*{\section}{0pt}{2.0ex plus .5ex minus .2ex}{1.05ex plus .2ex}
\titleformat{\subsection}{\normalfont\normalsize\bfseries}
  {\thesubsection.}{.5em}{}
\titlespacing*{\subsection}{0pt}{1.8ex plus .4ex minus .2ex}{.65ex}
\titleformat{\paragraph}[runin]{\normalfont\itshape}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{1.25ex plus .2ex}{.55em}
\renewenvironment{abstract}
  {\begin{list}{}{\setlength{\leftmargin}{7mm}\setlength{\rightmargin}{7mm}
                   \setlength{\topsep}{.4em}\setlength{\parsep}{0pt}}
   \item\relax\small\textsc{Abstract.}\enspace\ignorespaces}
  {\end{list}}
\numberwithin{equation}{section}
\newtheoremstyle{journal}{8pt plus 2pt}{8pt plus 2pt}
  {\itshape}{}{\normalfont\scshape}{.}{.55em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}
\theoremstyle{journal}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{inputthm}[theorem]{External input}

\theoremstyle{remark}

\newcommand{\F}{\mathbb F_2}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\prob}{\mathbb P}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\fnorm}[1]{\lVert #1\rVert_{\mathrm F}}

\newcommand{\id}{\mathrm{Id}}
\newcommand{\wt}{\operatorname{wt}}

\newcommand{\eps}{\varepsilon}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\fid}{\mathcal F}
\newcommand{\one}{\mathbf 1}
\newcommand{\rate}{c_\star}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\oaisource}{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Arithmetic-tensor-geometry-December-11-2026/build/main.tex}
\newcommand{\oailink}[2]{\href{\oaisource\#L#1}{#2}}
\author{Yimin Lu \and Xuzhihan Ding}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE An exponential lower bound on the\\[3pt]
approximate stabilizer rank of \(T\)-state powers\par}
\vspace{.65em}
\begin{tabular*}{0.91\textwidth}{@{\extracolsep{\fill}}cc@{}}
  {\large Yimin Lu} & {\large Xuzhihan Ding}\\[2pt]
  {\small\href{mailto:lym23@mails.tsinghua.edu.cn}{\texttt{lym23@mails.tsinghua.edu.cn}}}
  &{\small\href{mailto:dingxzh21@mails.tsinghua.edu.cn}{\texttt{dingxzh21@mails.tsinghua.edu.cn}}}
\end{tabular*}\par
\vspace{5pt}
{\small Yau Mathematical Sciences Center, Tsinghua University\\
        Qiuzhen College, Tsinghua University\par}
\vspace{5pt}
{\small\itshape 13 December 2026\par}
\vspace{.55em}
\rule{.23\linewidth}{.45pt}
\end{center}

\begin{abstract}
Approximating \(n\) copies of the magic state \(\ket T\)
to Euclidean error \(0\le\eps<1\) requires at least
\((1-\eps^2)2^{561n/162500}\) stabilizer states, assuming the planar
spectral and correlation theorems of OpenAI's \emph{Arithmetic tensor
geometry}. More generally, every nonzero linear combination of \(r\)
stabilizer states has squared fidelity at most \(r\,2^{-561n/162500}\)
with \(\ket T^{\otimes n}\). We allow entangled stabilizer states
and arbitrary complex coefficients.
\end{abstract}

\section*{Acknowledgments}
We used OpenAI's preprint \emph{Arithmetic tensor geometry}~\cite{ATG}
in the proof of Theorem~\ref{thm:main}.

\section{Introduction and main result}\label{sec:intro}

An exact stabilizer decomposition of a quantum state may require many
terms even if a nearby vector has a short decomposition. For classical
simulation, the cost of approximating the state to a prescribed accuracy
is often the relevant quantity. We study how this cost grows for tensor
powers of the single-qubit magic state \(\ket T\).

Write \(\omega=e^{i\pi/4}\) and set
\[
  \ket T=2^{-1/2}(\ket0+\omega\ket1),\qquad
  \theta_n=\ket T^{\otimes n}.
\]
Let \(\Stab_n\) consist of the unit vectors obtained from
\(\ket0^{\otimes n}\) by Clifford unitaries, up to phase.
For \(v\in(\C^2)^{\otimes n}\) define
\[
 \chi(v)=\min\left\{r:\ v=\sum_{j=1}^r c_j s_j,\quad
      c_j\in\C,\ s_j\in\Stab_n\right\},\qquad \chi(0)=0.
\]
The stabilizer states \(s_j\) may be entangled across all \(n\) qubits
and need not be orthogonal. We allow arbitrary complex coefficients.
We use the Euclidean definition of approximate stabilizer rank
from~\cite[Definition 2.14]{SL}. We also write \(\fid_n(v)\) for the
squared fidelity of \(v\) with \(\theta_n\). Thus
\[
 \chi_\eps(\theta_n)=\min_{\nrm{v-\theta_n}_2\le\eps}\chi(v),\qquad
 \fid_n(v)=\frac{|\ip{\theta_n}{v}|^2}{\nrm v_2^2}\quad(v\ne0).
\]
The approximant need not be normalized. All logarithms are to base
two unless written as \(\ln\). Terminating decimals denote exact rationals.

\begin{theorem}\label{thm:main}
Assume the planar spectral properties and the correlation inequality
in External input~\ref{in:ATG}. For every integer \(n\ge1\) and every
nonzero \(n\)-qubit vector \(v\),
\begin{equation}\label{eq:main}
  \fid_n(v)\le \chi(v)\,2^{-\rate n},
  \qquad \rate=\frac{561}{162500}=0.003452307692\ldots .
\end{equation}
Consequently, for every \(0\le\eps<1\),
\begin{equation}\label{eq:approx}
 \chi_\eps(\theta_n)\ge (1-\eps^2)\,2^{\rate n}.
\end{equation}
\end{theorem}

To deduce~\eqref{eq:approx} from~\eqref{eq:main}, take any
\(v\) with \(\nrm{v-\theta_n}_2\le\eps<1\). Then \(v\ne0\), and
orthogonal projection onto the complex line through \(v\) gives
\(1-\fid_n(v)=\min_{a\in\C}\nrm{\theta_n-av}_2^2\le\eps^2\).
The bound also holds if one requires \(v\) to be normalized.
For each fixed \(0\le\eps<1\), it implies
\(\chi_\eps(\theta_n)\ge 2^{0.00345n}\) for all sufficiently large \(n\).

\paragraph{Related work.}
Bravyi and Gosset~\cite{BG} give an approximation algorithm with
exponent \(-\log\cos^2(\pi/8)=0.2284466968\ldots\) at fixed positive error.
Sinha and Lovitz~\cite[Corollary 6.4]{SL} prove an
\(\Omega_\eps(n^2/\log n)\) lower bound for powers of a single-qubit
nonstabilizer state. For exact stabilizer rank, Liu and
Zhou~\cite[Section 2]{LZ} obtain an exponential lower bound by
combining OpenAI's planar tensor geometry~\cite{ETG} with the
tripartite stabilizer normal form of Bravyi, Fattal and
Gottesman~\cite{BFG}. We use Liu and Zhou's reflected triangles and
controlled-swap contraction. To pass from high fidelity to arbitrary
positive fidelity, we use the Clifford averaging idea of Kalra and
Sinha~\cite[Section 5]{KS}.

\paragraph{Why the contraction needs a correction.}
Consider first what the construction does to two copies of the ideal
input. From each copy we obtain an \(h\)-bit control register and
groups of data pairs. We encode a control string \(a\) as \(aG\) over
\(\F\), where \(G\) is a binary matrix. The permutation \(S_{aG}\)
swaps the qubits of each data pair in group \(j\) when \((aG)_j=1\).
For controls \(a\) and \(a+k\), the two permutations compose to
\(S_{kG}\). As we derive in Section~\ref{sec:contraction}, the
contraction for ideal inputs is
\[
 M_{\mathrm{ideal}}=\sum_{k\in\F^h} X^k\otimes S_{kG},
 \qquad X^k\ket a=\ket{a+k}.
\]
The term \(k=0\) is the identity \(I\). Every other term is a unitary
matrix of the same size, supported on a different set of control
indices. Orthogonality in the Frobenius inner product gives
\[
 \nrm{M_{\mathrm{ideal}}-I}_{\mathrm F}^2
   =(2^h-1)\nrm I_{\mathrm F}^2 .
\]
Thus the contraction can be far from \(I\) even before we introduce
approximation error.

\paragraph{Two estimates for the same correction.}
The geometry in Section~\ref{sec:prices} assigns a logarithmic cost to
tensors. Each control bit adds \(2\) to the cost of \(I\) and only
\(2x\), with \(x=0.56\), to our upper bound on the cost of constructing
the contraction from two stabilizer states. To make this gap linear in
the input length, we need linearly many controls. We must then account
for exponentially many nonzero differences \(k\).

For the actual contraction \(M\), we seek a tensor \(R\) of low cost
such that \(M-R\) is close to \(I\). For each \(k\ne0\) we include
in \(R\) the terms with few errors on the groups swapped by \(S_{kG}\).
One label shared between two sites suffices to describe the action of
these errors on the swapped data (Section~\ref{sec:routing}).
For the terms left in \(M-R\), we bound the mean squared distance
to \(I\) (Section~\ref{sec:tails}). We choose the threshold as a
function of the fraction of groups swapped. Section~\ref{sec:code}
finds one code for which both estimates hold after summing over \(k\).
The correlation theorem of~\cite{ATG} then forces a large rank at high
fidelity. Clifford averaging and tensor powers give~\eqref{eq:main}
for every length and fidelity.

\section{Spectral input and the four output sites}\label{sec:prices}

We compare the cost of constructing \(M\) from two short stabilizer
decompositions with the cost forced by the correlation of \(M-R\)
with \(I\). We first state the external results that make these two
estimates comparable.

\subsection{What we use from arithmetic tensor geometry}
A tensor on a finite set \(S\subset\R^2\) has a complex vector space
at each site. We take the tensor product of all factors at the same
site. A \emph{restriction} applies one linear map at each site, with
no isometry requirement. For nonempty \(U\subseteq S\), let
\(\Delta(U)\) be half the perimeter of its convex hull. For a segment
this is its length, and for a singleton it is zero. A shared label
of size \(d\) on \(U\) is the unnormalized diagonal tensor
\[
   D_U(d)=\sum_{j=1}^d\bigotimes_{u\in U} e_j ,
\]
with one-dimensional factors elsewhere. A label on two sites is a
\emph{wire}. A binary wire is an unnormalized EPR pair.

\begin{inputthm}[OpenAI, complex planar case]\label{in:ATG}
We use the following statements from~\cite{ATG}.
\begin{enumerate}
\item There is a nonempty family of compatible ordinary spectral
systems on the whole Euclidean plane. For each such system \(H\) and
each finite \(S\) of positive diameter, write
\(\Phi_{H,S}(V)=2^{H(V)/\Delta(S)}\), with \(H(0)=-\infty\).
This is a spectral point. It takes value one on nonzero simple tensors,
is multiplicative under tensor product, is additive under direct sum
with disjoint blocks at every site, and cannot increase under
restriction. Adding or removing trivial factors preserves the
\emph{spectral cost} \(H(V)\). Every system satisfies
\begin{equation}\label{eq:label}
 H(D_U(d))=\Delta(U)\log d .
\end{equation}
\item Suppose \(I=\bigotimes_\nu D_{U_\nu}(d_\nu)\), with
\(|U_\nu|\ge2\) and \(d_\nu\ge2\), where supports may repeat.
Set \(w(I)=\sum_\nu\Delta(U_\nu)\log d_\nu\). For any complex tensor
\(V\) of the same format as \(I\) with
\(\gamma=|\ip V I_{\mathrm F}|/(\fnorm V\fnorm I)>0\), one has
\begin{equation}\label{eq:ATG}
  \sup_H H(V)\ \ge\ w(I)-\Delta(S)\log(\gamma^{-2}).
\end{equation}
\end{enumerate}
\end{inputthm}

\paragraph{Sources of the two statements.}
Part~1 uses the spectral assertion of
\oailink{234-L255}{Theorem 1.1} and the flat diagonal law of
\oailink{819-L826}{Theorem 4.2} in~\cite{ATG}.
For Part~2, the case \(d=2\) of \oailink{1279-L1281}{Theorem 5.8}
provides a modular spectral \(2\)-flat. This is the hypothesis needed
to apply \oailink{2381-L2418}{Theorem 8.3} over \(F=\C\).
Its correlation inequality~\eqref{eq:ATG} allows arbitrary complex
entries, so we need no dyadic restriction on \(V\). We take these
results as assumptions throughout.

The supremum in~\eqref{eq:ATG} runs over all ordinary systems on the
whole plane. Since the lower bound concerns this supremum, we cannot
choose a system in advance. We therefore bound \(M\) and \(R\) from
above uniformly over the same family.

\paragraph{Adding tensors and contracting wires.}
The logarithmic cost \(H\) adds under tensor products. For ordinary
sums we first work with \(\Phi_{H,S}\). At each site the map that adds
the components of a direct sum restricts \(\bigoplus_j V_j\) to
\(\sum_j V_j\). Monotonicity and additivity on direct sums give
\begin{equation}\label{eq:subadd}
 \Phi_{H,S}\Big(\sum_j V_j\Big)\le\sum_j\Phi_{H,S}(V_j).
\end{equation}
For \(r\) summands, bounding the right side by \(r\) times its largest
term and taking logarithms yields
\[
 H\Big(\sum_{j=1}^r V_j\Big)
 \le \max_{1\le j\le r} H(V_j)+\Delta(S)\log r .
\]
A nonzero scalar factor leaves \(H\) unchanged because multiplication
by that scalar is reversible at one site.

A wire of dimension \(d\) and length \(b\) costs \(b\log d\)
by~\eqref{eq:label}. To bound the cost of a network, take the tensor
product of its wires, apply linear functionals at the auxiliary sites
and remove the resulting one-dimensional factors. The sum of the wire
costs bounds \(H\) from above. Compatibility lets us do this separately
for each summand, even if the auxiliary sites differ
\cite[Section 3]{ATG}. The factor \(\Delta(S)\) in the sum bound
therefore depends on the output sites at the time of addition. It will
be \(1+x\) on each source triangle and \(W\) at the four output sites.

\subsection{The rank cost of two reflected triangles}\label{sec:triangles}
Fix
\[
 \begin{gathered}
 x=0.56,\qquad y=\sqrt{1-x^2},\\
 A=(x,y),\quad B=(-x,y),\quad A'=-A,\quad B'=-B,\quad C=(0,0).
 \end{gathered}
\]
The triangle \(ABC\) and its reflection \(A'B'C\) have side lengths
\(2x,1,1\) and half-perimeter \(1+x\). Let \(S=\{A,B,A',B'\}\).
Then \(\Delta(S)=W=2(x+y)\).
For integers \(q,h\ge1\), identify matrices from \(A'B'\) to \(AB\)
with tensors on \(S\) using the standard bases. The identity matrix
\[
 I=D_{\{A,A'\}}(2^{q+h})\otimes D_{\{B,B'\}}(2^q)
\]
has \(q+h\) binary wires of length two on \(AA'\) and \(q\) on \(BB'\).
Consequently,
\begin{equation}\label{eq:I}
 w(I)=4q+2h,\qquad \fnorm I^2=2^{2q+h}.
\end{equation}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[
    x=19.5mm,y=19.5mm,line cap=round,line join=round,
    font=\small,text=ink,
    terminal/.style={inner sep=0pt,outer sep=3.5pt},
    heading/.style={font=\footnotesize\normalfont,anchor=base,inner sep=0pt},
    measure/.style={font=\footnotesize,inner sep=2pt,text=ink},
    bundle/.style={line width=.85pt,double=white,double distance=.8pt},
    direct/.style={draw=secondary,line width=.85pt,dash pattern=on 3pt off 2.1pt},
    relay/.style={draw=ink,line width=1.15pt}
  ]
    \def\swapVertices{%
      \coordinate (A)  at ( .56, .8284926071);
      \coordinate (B)  at (-.56, .8284926071);
      \coordinate (Ap) at (-.56,-.8284926071);
      \coordinate (Bp) at ( .56,-.8284926071);
      \coordinate (C)  at (0,0);
    }
    \def\swapTerminals{%
      \foreach \v in {A,B,Ap,Bp} \fill[ink] (\v) circle[radius=1.75pt];
      \node[terminal,right] at (A)  {\(A\)};
      \node[terminal,left]  at (B)  {\(B\)};
      \node[terminal,left]  at (Ap) {\(A'\)};
      \node[terminal,right] at (Bp) {\(B'\)};
    }
    \begin{scope}[xshift=-49mm]
      \swapVertices
      \draw[ink,fill=ink!6,line width=1pt] (C) -- (A) -- (B) -- cycle;
      \draw[ink,fill=ink!6,line width=1pt] (C) -- (Ap) -- (Bp) -- cycle;
      \path (B) -- node[measure,above] {\(2x\)} (A)
            (Ap) -- node[measure,below] {\(2x\)} (Bp);
      \foreach \v in {B,Ap} \path (C) -- node[measure,left=1pt] {\(1\)} (\v);
      \foreach \v in {A,Bp} \path (C) -- node[measure,right=1pt] {\(1\)} (\v);
      \fill[ink] (C) circle[radius=1.75pt];
      \node[terminal,right] at (C) {\(C\)};
      \swapTerminals
      \node[heading] at (0,-1.24) {\textbf{(a)}\enspace Source triangles};
    \end{scope}
    \begin{scope}
      \swapVertices
      \draw[secondary,bundle] (B) -- (Bp);
      \draw[white,line width=5.5pt] (Ap) -- (A);
      \draw[ink,bundle] (Ap) -- (A);
      \path (C) -- node[left=2pt,text=secondary!80!ink] {\(q\)} (B)
            (C) -- node[right=2pt,text=ink] {\(q+h\)} (A);
      \swapTerminals
      \node[heading] at (0,-1.24) {\textbf{(b)}\enspace Target \(I\)};
    \end{scope}
    \begin{scope}[xshift=49mm]
      \swapVertices
      \coordinate (Dp) at ( .36,0);
      \coordinate (Dm) at (-.36,0);
      \foreach \v in {A,B,Ap,Bp} \draw[direct] (C) -- (\v);
      \draw[relay] (A) -- (Dp) -- (Bp) (B) -- (Dm) -- (Ap);
      \foreach \v in {Dp,Dm} {
        \draw[relay,->,shorten >=2.3pt] (C) -- (\v);
        \fill[ink] (\v) circle[radius=1.75pt];
      }
      \fill[ink] (C) circle[radius=1.75pt];
      \node at (0,.235) {\(C\)};
      \node[terminal,right] at (Dp) {\(D_+\)};
      \node[terminal,left]  at (Dm) {\(D_-\)};
      \swapTerminals
      \node[heading] at (0,-1.24) {\textbf{(c)}\enspace Correction network};
    \end{scope}
  \end{tikzpicture}
  \caption{Geometry of the construction. Both source triangles have side lengths
    \(2x,1,1\). In \(I\), the \(q+h\) wires along \(AA'\) cross the \(q\) wires
    along \(BB'\) without a joint. In~(c), the dashed segments carry unswapped
    data and controls from \(C\) to the endpoints. The two horizontal wires
    carry the same error label to \(D_+\) and \(D_-\), which serve the swapped
    pairs \(A,B'\) and \(B,A'\), respectively (Section~\ref{sec:routing}).}
  \label{fig:geometry}
\end{figure}

The two inputs will first undergo stabilizer operations. To see why
these preserve the upper bound on rank, consider a Pauli measurement
with a specified outcome on a pure stabilizer state. A Pauli that
commutes with every stabilizer generator preserves their one-dimensional
common eigenspace, so the outcome is deterministic. Otherwise choose
one anticommuting generator, multiply each of the other anticommuting
generators by it, and replace it by the measured Pauli with the chosen
sign. The resulting independent commuting generators fix the projected
vector. In either case the output is zero or proportional to a pure
stabilizer state. For a stabilizer bra, first map it to a
computational basis bra by a Clifford, then measure each of its qubits
and remove the resulting fixed factors. Adding stabilizer ancillas
and applying Cliffords also preserve the class. These operations with
specified outcomes thus send a rank-\(r\) vector to a sum of at most
\(r\) stabilizer terms.

\begin{lemma}[Cost of the two inputs]\label{lem:source}
Apply the stabilizer operations above to each of two inputs of
stabilizer rank at most \(r\). Suppose that the first output has
\((q+h,q,2q)\) qubits at \(A,B,C\), respectively, and the second
has the same counts at \(A',B',C\). Now allow arbitrary local linear
maps at these sites. Write the resulting vectors as matrices \(V,V'\)
with columns indexed by a common basis at \(C\). For every system \(H\),
the contraction \(M=V(V')^\dagger\) satisfies
\begin{equation}\label{eq:source}
 H(M)\le 4q+2xh+2(1+x)\log r .
\end{equation}
\end{lemma}

\begin{proof}
By the tripartite stabilizer normal form~\cite[Section VI, Theorem 5]{BFG},
after splitting off local pure factors, a pure stabilizer state is
locally Clifford equivalent to a product of EPR pairs and three-party
GHZ states. To check the full-local-rank hypothesis, any nontrivial
stabilizer supported on one party can be mapped within that party to
\(Z\) on one qubit, with the sign adjusted. That qubit splits off.
Iterate until no such stabilizer remains. Taking partial traces in the
stabilizer projector \(2^{-n}\sum_{P\in\mathcal S}P\), for a stabilizer
group \(\mathcal S\) on \(n\) qubits, now gives maximally mixed one-party
marginals. If a party becomes empty, Schmidt decomposition gives
a restriction of a single wire of dimension at most \(2^{\min(n_1,n_2)}\)
between the remaining parties with \(n_1,n_2\) qubits.

Charge each qubit at \(A,B\) weight \(x\) and each at \(C\) weight \(1-x\).
An EPR pair costs the sum of its endpoint weights, \(2x\) or \(1\).
A GHZ state costs \(1+x=x+x+(1-x)\) by~\eqref{eq:label}. Local pure
factors cost zero. Each term therefore costs at most
\[
 x(q+h)+xq+(1-x)2q=2q+xh.
\]
Applying~\eqref{eq:subadd} to at most \(r\) terms on the triangle
costs at most another \((1+x)\log r\). The final local maps cannot
increase this bound. For the second triangle we need
\(\overline{V'}\). Complex conjugation preserves the stabilizer class
and conjugates each local map, so the same argument on the reflected
triangle gives the same bound. This applies even if \(H\) itself has
no reflection or conjugation symmetry.

Insert trivial factors so that both tensors have the same set of
sites. Take their tensor product and apply
\(\ket i\ket j\mapsto\mathbf1_{i=j}\) at \(C\). This contraction gives
\(M\) and costs at most the sum of the two bounds.
\end{proof}

For \(r=1\), the upper bound in~\eqref{eq:source} falls short of
\(w(I)\) by \(2(1-x)h\). We can use this gap even when \(M\) is far
from \(I\), provided that a correction \(R\) meets two conditions.
Its removal must leave a small Frobenius error, and \(R\) itself
must have small spectral value relative to \(I\).

\begin{lemma}[Comparison at the output]\label{lem:comparison}
Suppose \(M\) satisfies~\eqref{eq:source} and a tensor \(R\) on \(S\)
satisfies
\begin{equation}\label{eq:goal}
 \fnorm{M-R-I}\le\tfrac12\fnorm I,\qquad
 \sup_H \frac{\Phi_{H,S}(R)}{\Phi_{H,S}(I)}\le\tfrac14 .
\end{equation}
Then
\begin{equation}\label{eq:rank}
 \log r\ge\frac{1-x}{1+x}h-\frac{W}{2(1+x)}
          =\frac{11}{39}h-\frac{W}{2(1+x)}.
\end{equation}
\end{lemma}

\begin{proof}
Set \(V=M-R\). By~\eqref{eq:goal}, \(V\ne0\) and the distance from
\(I\) to \(\C V\) is at most \(\fnorm I/2\). This distance is
\(\fnorm I\sqrt{1-\gamma^2}\), so \(\gamma^2\ge3/4\).
Since \(H(I)=w(I)\) for every \(H\), dividing~\eqref{eq:ATG} by
\(W\) and exponentiating gives the first inequality below. Applying
\eqref{eq:subadd} to \(M+(-R)\) and using~\eqref{eq:goal} gives
the second.
\[
 \frac34\le \sup_H\frac{\Phi_{H,S}(M-R)}{\Phi_{H,S}(I)}
 \le \sup_H\frac{\Phi_{H,S}(M)}{\Phi_{H,S}(I)}+\frac14 .
\]
It follows that the supremum of the ratio for \(M\) is at least
\(1/2\), whether or not any system attains it. By~\eqref{eq:source}
and~\eqref{eq:I} this requires
\(4q+2xh+2(1+x)\log r\ge4q+2h-W\). Solving for \(\log r\)
gives~\eqref{eq:rank}.
\end{proof}

\section{A stabilizer construction with many controls}\label{sec:construction}

We construct one of the matrices in Lemma~\ref{lem:source}. Each
column will be indexed by a product of Bell states. In a given row
block, a binary control string determines which pairs of qubits in
that product are swapped. The phases of \(\theta_N\) will supply the
controlled swaps.

Let \(m\) run through positive multiples of \(3800\) and put
\begin{equation}\label{eq:parameters}
 N=\tfrac32 m,\quad L=m/19,\quad q=9L,\quad
 \rho=0.01836,\quad h=\lfloor\rho m\rfloor .
\end{equation}
Of the \(N\) input qubits, we retain \(m\) and project the others
onto stabilizer bras. Each of the \(L\) groups of nineteen retained
qubits will encode nine data pairs. The groups share \(h\) control
bits. All block and measurement counts are integral.

We use binary row vectors, the usual dot product over \(\F\), and
Hamming weight \(\wt(\cdot)\). Write \(X,Y,Z\) for the Pauli
matrices and \(Z^e=\bigotimes_i Z^{e_i}\).
Since \(\ip{T}{ZT}=0\), the vectors \(Z^e\theta_N\), \(e\in\F^N\),
form an orthonormal basis. We first treat inputs of the form
\begin{equation}\label{eq:good}
 \psi=\sum_{e\in\F^N}\alpha_e Z^e\theta_N,\qquad
 \alpha_0=1,\qquad\sum_{e\ne0}|\alpha_e|^2\le0.01,\qquad \chi(\psi)=r.
\end{equation}
The \(\alpha_e\) are coordinates in this basis, independent of the
choice of a stabilizer decomposition of \(\psi\). We call \(e\) an
\emph{error word}. No distribution on error words is assumed.
Section~\ref{sec:code} removes the high-fidelity assumption in
\eqref{eq:good} by averaging Clifford images of the input.

\subsection{Random signs and projections}\label{sec:projections}
Two distinct error words can agree on all retained positions. To keep
their contributions orthogonal in the second moment, we attach a
random sign to each word before projecting out any qubits.
Let \(J=(X+Y)/\sqrt2\). Conjugation by \(J\) interchanges \(X,Y\) and
negates \(Z\), so \(J\) is Clifford. Its matrix has off-diagonal
entries \(\overline\omega,\omega\), in that order. Thus
\(J\ket T=\ket T\) and \(JZ\ket T=-Z\ket T\).
Choose \(b\) uniformly in \(\F^N\) and apply \(J^b\), using the same
tensor-product convention as for \(Z^e\). The resulting sign on the
original word \(e\) is \((-1)^{b\cdot e}\).

Choose a uniform permutation \(\pi\) of the \(N\) positions independently of \(b\).
Keep the first \(m\) permuted positions, denoting the restricted word
by \(e_*\). Partition the next \(0.49m\) positions into \(0.245m\) pairs
and project each pair onto
\(\ket\beta=(\ket{00}+i\ket{11})/\sqrt2\). Project each of the last
\(0.01m\) positions onto \(\ket+=(\ket0+\ket1)/\sqrt2\).
Both bras are stabilizer bras.
Divide each contraction by its nonzero overlap with the ideal input.
For error bits \(r_1,r_2\in\{0,1\}\), the ratios are
\begin{align}
 \frac{\bra\beta(Z^{r_1}\ket T\otimes Z^{r_2}\ket T)}
      {\bra\beta(\ket T\otimes\ket T)}
   &=\frac{1+(-1)^{r_1+r_2}}{2},\label{eq:pair}\\
 \frac{\bra+ Z^{r_1}\ket T}{\bra+\ket T}
   &=\frac{1+(-1)^{r_1}\omega}{1+\omega}.
 \label{eq:single}
\end{align}
For the first equality use \(-i\omega^2=1\). The squared modulus
for a single erroneous bit in~\eqref{eq:single} is
\(u=|1-\omega|^2/|1+\omega|^2=3-2\sqrt2<0.172\).
Let \(\eta_e\) be the product of the ratios on the discarded positions.
We have \(|\eta_e|\le1\), \(\eta_0=1\), and the surviving vector is
\begin{equation}\label{eq:survive}
 \sum_e \alpha_e(-1)^{b\cdot e}\eta_e Z^{e_*}\theta_m .
\end{equation}
We divide only by overlaps with the ideal input, so no success
probability depending on \(\psi\) enters~\eqref{eq:survive}.
For a given code, expectations are over the signs and permutations
unless indicated otherwise. We keep the original index \(e\) because
distinct words can have the same restriction \(e_*\).

\subsection{Encoding nine swaps in nineteen qubits}\label{sec:encoding}
Let \(G\in\F^{h\times L}\) have full row rank. Section~\ref{sec:code}
will choose \(G\). A control \(a\in\F^h\) specifies a codeword \(c=aG\).
Divide the \(q\) data pairs into \(L\) groups of nine and let \(S_c\)
swap the two qubits in every pair in group \(j\) whenever \(c_j=1\).

To see which phase we need to realize, use the Bell basis
\[
 \ket{B_\xi}=\bigotimes_{i=1}^q\ket{B_{s_i,t_i}},\qquad
 \ket{B_{s,t}}=(\id\otimes X^s Z^t)\frac{\ket{00}+\ket{11}}{\sqrt2}.
\]
Here \(\xi=(s_i,t_i)_{i=1}^q\) and \(\xi_j\) denotes the eighteen
label bits in group \(j\). Only \(\ket{B_{1,1}}\) is antisymmetric,
so a single swap has eigenvalue \((-1)^{st}\) on \(\ket{B_{s,t}}\).
Consequently,
\[
 S_c\ket{B_\xi}=(-1)^{\sum_j c_j Q_j(\xi_j)}\ket{B_\xi},
 \qquad Q_j(\xi_j)=\sum_{i\text{ in }j}s_it_i\quad\text{in }\F.
\]
The computational basis amplitude of \(\theta_m\) at \(w\) has phase
\(\omega^{\wt(w)}\). We encode the eighteen label bits of each group
as an even-weight word of length nineteen. Complementing that word
when \(c_j=1\) changes its parity and produces the required swap sign,
up to phases that we can remove locally and a quadratic sign that we
can implement by Clifford gates.

\begin{lemma}\label{lem:encoding}
Let \(E\subset\F^{19}\) be the even-weight subspace. There is a linear
isomorphism \(D:\F^{18}\to E\) and a linear form \(\ell\) such that,
for \(w_j=D(\xi_j)+c_j\one_{19}\),
\begin{equation}\label{eq:phase}
 \omega^{\wt(w_j)}(-1)^{c_j\ell(\xi_j)}
 =\omega^{\wt(D(\xi_j))}\omega^{19c_j}(-1)^{c_jQ_j(\xi_j)} .
\end{equation}
The joint map \((a,\xi)\mapsto w(a,\xi)=(w_1,\ldots,w_L)\)
is linear and injective.
\end{lemma}

\begin{proof}
The dot product is alternating on \(E\). It is nondegenerate there,
since \(E^\perp=\langle\one_{19}\rangle\) and \(\one_{19}\notin E\).
The function \(Q_E(v)=\wt(v)/2\bmod 2\) on \(E\) satisfies
\[
 Q_E(v+w)+Q_E(v)+Q_E(w)=v\cdot w,
\]
by counting twice the positions on which both bits are one.
We want \(Q_E\circ D\) to differ from \(Q_j\) by a linear form. It
suffices to match their polar forms, so we choose a symplectic basis
of \(E\) pairing each \(s_i\) with \(t_i\).
Explicitly, for \(i=1,\ldots,9\), put
\(d_i=e_{19}+\sum_{k=1}^{2i-2}e_k\), where \(e_k\) are standard basis
vectors. The vectors \(d_i+e_{2i-1},d_i+e_{2i}\) are even, have mutual
dot product one, and are orthogonal to the other pairs since the
intersection of supports then has even size. Their Gram matrix is
nonsingular. Send the nine standard coordinate pairs to these pairs
to obtain \(D\). The polar forms of \(Q_E\circ D\) and \(Q_j\) agree.
It follows that \(Q_E\circ D+Q_j\) vanishes at zero and is additive.
It is therefore a linear form \(\ell\), the same for every group.

When \(c_j=0\), \eqref{eq:phase} is immediate. When \(c_j=1\),
the complement has weight \(19-\wt(D(\xi_j))\). As \(\wt(D(\xi_j))\)
is even,
\[
 \omega^{-2\wt(D(\xi_j))}
 =(-1)^{\wt(D(\xi_j))/2}
 =(-1)^{Q_j(\xi_j)+\ell(\xi_j)}.
\]
This proves the identity. Finally the parity of \(w_j\) is \(c_j\).
All parities together determine \(a\) by full row rank of \(G\).
Subtracting the constant words \(c_j\one_{19}\) then recovers every
\(\xi_j\) through \(D^{-1}\).
\end{proof}

We implement the amplitude restriction
\(\sum_w t_w\ket w\mapsto\sum_{a,\xi}t_{w(a,\xi)}\ket{a,\xi}\)
by extending the images of a basis under the injection to a basis of
\(\F^m\). The inverse basis change is a reversible binary linear circuit,
hence Clifford. Postselect the remaining \(m-h-2q=L-h\) coordinates
on zero. The signs \((-1)^{\sum_j c_j\ell(\xi_j)}\) are quadratic in
the input bits and can be implemented with controlled-\(Z\) and \(Z\)
gates.

Keep \(a\) at \(A\) and \(\xi\) at \(C\). Prepare \(\ket{B_\xi}\)
coherently on fresh qubits at \(A,B\). Starting with EPR pairs,
apply a controlled \(Z\) from each \(t_i\) and then a controlled
\(X\) from each \(s_i\) to the second qubit of the corresponding pair.
This Clifford circuit leaves \(q+h\) qubits at \(A\), \(q\) at \(B\)
and \(2q\) at \(C\), exactly the counts in Lemma~\ref{lem:source}.

Two phases on the right of~\eqref{eq:phase} remain to be removed.
Their products over the groups are
\(\omega^{\sum_j\wt(D(\xi_j))}\) and \(\omega^{19\wt(aG)}\).
The first depends only on \(\xi\) at \(C\), the second only on \(a\)
at \(A\). We apply their inverses as the final local maps allowed by
Lemma~\ref{lem:source}. These maps need not be Clifford.

\subsection{The matrix of a single copy}\label{sec:single}
For the ideal input, the sign left by~\eqref{eq:phase} acts on
\(\ket{B_\xi}\) as \(S_{aG}\). An error word \(e\) contributes the
additional sign \((-1)^{e_*\cdot w(a,\xi)}\) from~\eqref{eq:survive}.
We separate its dependence on the controls and the Bell labels.
Write \(e_{*,j}\) for the nineteen retained error bits in group \(j\).
By linearity there are unique \(\sigma_e\in\F^h\) and
\(\tau_e\in\F^{2q}\) such that
\begin{equation}\label{eq:characters}
 e_*\cdot w(a,\xi)
 =\sum_j\big[e_{*,j}\cdot D(\xi_j)+
 (e_{*,j}\cdot\one_{19})(aG)_j\big]
 =\sigma_e\cdot a+\tau_e\cdot\xi .
\end{equation}
In particular the group-\(j\) part of \(\tau_e\) depends only on
\(e_{*,j}\) and depends linearly on it. Define \(P_e\) by
\(P_e\ket{B_\xi}=(-1)^{\tau_e\cdot\xi}\ket{B_\xi}\).
On a single pair, \(Z\otimes Z\) reads the character \((-1)^s\)
and \(X\otimes X\) reads \((-1)^t\). Hence \(P_e\) is a product of
one-qubit Pauli operators up to an overall sign, and is Hermitian.
It commutes with all \(S_c\) and all other such character operators.

The factor \(2^{m/2}\) cancels the common amplitude magnitude of
\(\theta_m\). In the resulting matrix \(V\), the column indexed by
\(\xi\) and the row block indexed by \(a\) give the data vector
\begin{equation}\label{eq:V}
 V_{a,\xi}=\sum_e\alpha_e(-1)^{b\cdot e}\eta_e
   (-1)^{\sigma_e\cdot a}P_e S_{aG}\ket{B_\xi}.
\end{equation}
All rescalings of the input are common to the entire vector. In
particular, the factors \(\eta_e\) from the projections remain in
the sum and will enter the error estimate.

\section{Contraction and the cost of the correction}\label{sec:contraction}

\subsection{Grouping the contraction by control difference}
Construct \(V'\) from the same \(\psi\) and \(G\), using an independent
sign vector \(b'\) and permutation \(\pi'\). In this copy \(f_*\)
denotes the restriction of \(\pi'f\) to the retained positions.
Primes on \(\eta'_f,\sigma'_f,\tau'_f,P'_f\) indicate the use of
\(\pi'\). Thus the two copies share a code and a Bell basis, while
the random choices in one copy are independent of those in the other.
In the product \(M=V(V')^\dagger\), write the two control indices
as \(a,a+k\). Since \(\sum_\xi\ket{B_\xi}\bra{B_\xi}=\id\), the
data operator for a pair \(e,f\) in this block equals
\[
 P_e S_{aG}\Big(\sum_\xi\ket{B_\xi}\bra{B_\xi}\Big)
 S_{(a+k)G}^\dagger(P'_f)^\dagger
 =P_eP'_f S_{kG}.
\]
Here \(S_cS_{c'}=S_{c+c'}\), and the swaps commute with the
operators \(P_e,P'_f\) because all three are diagonal in the Bell
basis. Collecting the control phases and then the scalar coefficients
in~\eqref{eq:V} gives, for \(k\in\F^h\),
\begin{align}
 U_{k,e,f}
 &=\left(\sum_{a\in\F^h}(-1)^{\sigma_e\cdot a+
        \sigma'_f\cdot(a+k)}\ket a\bra{a+k}\right)
        \otimes P_eP'_f S_{kG},\label{eq:U}\\
 M_k&=\sum_{e,f\in\F^N}
    \alpha_e\overline{\alpha_f}\,(-1)^{b\cdot e+b'\cdot f}
    \eta_e\overline{\eta'_f}\,U_{k,e,f},\qquad M=\sum_k M_k .
 \label{eq:M}
\end{align}
The control factor of \(U_{k,e,f}\) is a signed permutation matrix
and the data factor is unitary. Thus
\(\fnorm{U_{k,e,f}}^2=2^{2q+h}=\fnorm I^2\).
When \(e=f=0\), we recover \(U_{k,0,0}=X^k\otimes S_{kG}\) from
Section~\ref{sec:intro}. In particular, \(U_{0,0,0}=I\).

There are two sources of orthogonality. Different \(k\)'s have
disjoint support on the control indices. For a given \(k\), averaging
over the signs separates different pairs of error words.

\begin{lemma}[Second moment]\label{lem:orth}
Fix \(G,\pi,\pi'\). Let \(\mathcal A\) be a set of triples \((k,e,f)\)
determined by these data, and let \(M_{\mathcal A}\) denote the
corresponding sum in~\eqref{eq:M}. Then
\begin{equation}\label{eq:moment}
 \E_{b,b'}\frac{\fnorm{M_{\mathcal A}}^2}{\fnorm I^2}
 =\sum_{(k,e,f)\in\mathcal A}
 |\alpha_e|^2|\alpha_f|^2|\eta_e|^2|\eta'_f|^2 .
\end{equation}
If \(\mathcal A\) is random and conditionally independent of \(b,b'\)
given \(G,\pi,\pi'\), the identity holds conditional on \(\mathcal A\)
as well.
\end{lemma}

\begin{proof}
In the squared Frobenius norm, different control differences are
orthogonal by support. For each fixed \(k\), the sign in the cross
term between \((e,f)\) and \((\widetilde e,\widetilde f)\) has mean
\[
 \E_{b,b'}(-1)^{b\cdot(e+\widetilde e)+b'\cdot(f+\widetilde f)}
 =\one_{e=\widetilde e}\one_{f=\widetilde f}.
\]
The surviving terms have equal squared norm \(\fnorm I^2\) before
multiplication by their coefficients. Applying signs before discarding
positions enforces equality of the original \(N\)-bit words.
\end{proof}

In \(M_0\) the triple \((0,0,0)\) contributes \(I\) with coefficient
one. Applying Lemma~\ref{lem:orth} to the remaining triples with \(k=0\)
and using \(|\eta_e|,|\eta'_f|\le1\) gives
\begin{equation}\label{eq:zero}
 \E\frac{\fnorm{M_0-I}^2}{\fnorm I^2}
 \le\left(\sum_e|\alpha_e|^2\right)^2-1\le 0.0201 .
\end{equation}
The zero difference therefore needs no correction. For \(k\ne0\),
even the ideal term \(U_{k,0,0}\) has Frobenius norm \(\fnorm I\).
We will subtract that term together with a family of nearby terms
whose combined spectral cost we can control.

\subsection{A network for the low-weight terms}\label{sec:routing}
Fix \(k\ne0\) and let \(p=\wt(kG)/L\in(0,1]\). The support of
\(kG\) specifies the swapped groups. They contain exactly \(pq\)
data pairs and correspond to a set \(\mathcal J_k\) of \(pm\) positions
in the retained word. Set
\[
 Y_e=\wt(e_*|_{\mathcal J_k}),\qquad
 Y'_f=\wt(f_*|_{\mathcal J_k}).
\]
For a real threshold \(s\ge0\), let \(R_k\) be the part of \(M_k\)
with \(Y_e+Y'_f\le s\). This defines a sum of terms in a matrix
expansion, so no measurement of \(e\) or \(f\) is required.
Our correction will be \(R=\sum_{k\ne0}R_k\), with \(s\) allowed to
depend on \(p\).

The network in Figure~\ref{fig:geometry}(c) shortens the wires for
the \(pq\) swapped pairs. Two extra wires carry the same error label.
The next lemma bounds the saving from shorter wires after allowing
for the number of possible labels. In the resulting upper bound,
increasing \(s\) by one raises the exponent by \(B_0\).
Put \(z=0.36\) and define
\begin{equation}\label{eq:AB}
 \delta=4(1-\sqrt{1-2xz+z^2}),\quad
 A_0=\frac{9\delta/19-2z\log(26/25)}{W},\quad
 B_0=\frac{2z\log25}{W}.
\end{equation}
We verify \(A_0>0.0861\) and \(0<B_0<1.205\) in
Section~\ref{sec:certificate}.

\begin{lemma}\label{lem:low}
For every choice of the signs and permutations and every compatible
system \(H\),
\begin{equation}\label{eq:low}
 \frac{\Phi_{H,S}(R_k)}{\Phi_{H,S}(I)}
 \le 2^{-A_0pm+B_0s}.
\end{equation}
\end{lemma}

\begin{proof}
The test \(Y_e+Y'_f\le s\) uses both words separately. Once we have
selected the terms, the action of \(P_eP'_f\) on the swapped pairs
depends only on a single word. Indeed, by~\eqref{eq:characters} its
eigenvalue on the Bell states of these pairs is
\[
 (-1)^{\sum_{j:\,(kG)_j=1}(e_{*,j}+f_{*,j})\cdot D(\xi_j)}.
\]
Thus it suffices to send the label
\(\lambda=(e_*+f_*)|_{\mathcal J_k}\) to both sites that handle the
swapped data. Since \(\wt(\lambda)\le Y_e+Y'_f\le s\), we may take
the label set \(\Lambda\) to consist of all \(pm\)-bit words of weight
at most \(s\). Each index \(i\le s\) satisfies \(25^{s-i}\ge1\), so
the number \(D_p=|\Lambda|\) of possible labels obeys
\begin{equation}\label{eq:labelcount}
 D_p=\sum_{i=0}^{\min(pm,\lfloor s\rfloor)}\binom{pm}i
 \le 25^s\sum_{i=0}^{pm}\binom{pm}i25^{-i}
 =25^s(26/25)^{pm}.
\end{equation}
Every term in the restricted sum with the same \(\lambda\) has the
same operator on the swapped data. More explicitly, permute the local
tensor factors to put the swapped positions last. On those positions
write the Pauli product as \(U_\lambda^A\otimes U_\lambda^B\),
absorbing any scalar into the remaining coefficient. The swap of
two \(pq\)-qubit registers has matrix entries
\(\one_{i=j'}\one_{j=i'}\), with \(i,j\) the output indices and
\(i',j'\) the input indices. Thus
\begin{equation}\label{eq:blockfactor}
 (R_k)_{\nu,i,j,i',j'}=
 \sum_{\lambda\in\Lambda}
 T_\lambda(\nu)\,
 (U_\lambda^A)_{i,j'}(U_\lambda^B)_{j,i'} .
\end{equation}
Here \(\nu\) lists all control and unswapped indices at the four sites.
For each \(\lambda\), the array \(T_\lambda\) sums the control phases,
scalar coefficients and unswapped matrix entries over the selected
pairs \((e,f)\) with that label. These factors may vary between pairs
with the same label. Only the two Pauli operators in~\eqref{eq:blockfactor}
are common to all such pairs.

We realize~\eqref{eq:blockfactor} with the network of
Figure~\ref{fig:geometry}(c). At \(C\), send each index of \(\nu\)
to its terminal over a unit-length segment. These wires cost
\(4(1-p)q+2h\) in total. Join \(C\) to \(D_+=(z,0)\) and \(D_-=(-z,0)\)
by two wires of dimension \(D_p\). On its incident indices, \(C\)
uses the linear functional with entries
\[
   (\nu,\lambda_+,\lambda_-)\longmapsto
   \one_{\lambda_+=\lambda_-}\,T_{\lambda_+}(\nu).
\]
This costs \(2z\log D_p\) for the two label wires. The site \(D_+\)
has wires to \(A,B'\) and contracts its indices with the array
\((U_{\lambda_+}^A)_{i,j'}\). The site \(D_-\) does the same for
\(B,A'\) with \((U_{\lambda_-}^B)_{j,i'}\). Each of these last four
wires has dimension \(2^{pq}\) and length
\(\sqrt{(x-z)^2+y^2}=\sqrt{1-2xz+z^2}\).
Contracting the three auxiliary sites leaves exactly~\eqref{eq:blockfactor}.
The number of pairs summed in \(T_\lambda\) plays no role in the
wire dimensions.

It follows that
\begin{align*}
 H(R_k)
 &\le 4(1-p)q+2h+2z\log D_p+4pq\sqrt{1-2xz+z^2}\\
 &=w(I)-\delta pq+2z\log D_p\\
 &\le w(I)-W A_0pm+W B_0s ,
\end{align*}
where we used \(q=9m/19\) and~\eqref{eq:labelcount}.
Taking powers of two at scale \(W\) proves~\eqref{eq:low}.
\end{proof}

\section{Mean squared error after the correction}\label{sec:tails}
It remains to bound \(M_k-R_k\), the sum over \(Y_e+Y'_f>s\).
By Lemma~\ref{lem:orth}, the contribution of each pair of words to
the mean squared error carries the weight \(|\eta_e|^2|\eta'_f|^2\).
We first estimate this weight for one word under a random permutation.

The two projections in Section~\ref{sec:projections} play different
roles. A projected pair rejects a single error but accepts two
errors, so a word consisting entirely of ones survives all pair
projections. The single-qubit projections suppress precisely this
high-weight extreme. For sparse words, we use the loss from both
projections to pay for an exponential weight on the marked positions.

\begin{lemma}[A weighted sampling bound]\label{lem:sampling}
Fix an error word \(e\) of relative weight \(d=\wt(e)/N\).
Mark \(pm\) of the retained positions, with \(0<p\le1\), and let
\(Y_e\) count the ones in those positions after permutation. Set
\(\lambda_p=1+0.495/p\) and \(g(p)=\log\lambda_p\).
For the uniform permutation in one copy,
\begin{align}
 d\le0.05 &\quad\Longrightarrow\quad
 \E_\pi \big[|\eta_e|^2\lambda_p^{Y_e}\big]\le N+1,
 \label{eq:small}\\
 d>0.05 &\quad\Longrightarrow\quad
 \E_\pi |\eta_e|^2\le (N+1)\exp(-0.015m).
 \label{eq:large}
\end{align}
\end{lemma}

\begin{proof}
The permuted word has the distribution of \(N\) independent
Bernoulli\((d)\) bits conditional on total weight \(Nd\).
For \(0<d<1\), the ratio of consecutive binomial probabilities at
\(j+1\) and \(j\) is \((N-j)d/((j+1)(1-d))\). This exceeds one
for \(j<Nd\) and is less than one for \(j\ge Nd\). The mode \(Nd\)
thus has probability at least \(1/(N+1)\). At \(d=0,1\) its probability
is one. Conditioning on this event increases the expectation of any
nonnegative variable by at most a factor of \(N+1\).

In the independent model, each marked position contributes
\(1-d+d\lambda_p=1+0.495d/p\) to the weighted expectation.
A projected pair contributes the probability \((1-d)^2+d^2\) that
its bits agree, by~\eqref{eq:pair}. A single projected bit contributes
\(1-d+du\), by~\eqref{eq:single}. The unmarked retained bits each
contribute one. Multiplying these factors gives
\begin{equation}\label{eq:generating}
 (1+0.495d/p)^{pm}\,
 (1-2d+2d^2)^{0.245m}\,
 (1-(1-u)d)^{0.01m}.
\end{equation}
The choice of \(\lambda_p\) makes \(p(\lambda_p-1)=0.495\).
Thus the natural logarithm of the first factor is bounded above by
\(0.495md\), uniformly in the fraction \(p\) of marked positions.

Suppose \(d\le0.05\). Applying
\(-\ln(1-v)\ge v+v^2/2\) to \(v=2d(1-d)\) gives
\[
 -\ln(1-2d+2d^2)\ge 2d(1-2d^2+d^3)\ge 1.99d .
\]
Using \(\ln(1+t)\le t\) and \(1-u>0.828\), the natural logarithm
of~\eqref{eq:generating}, divided by \(m\), is at most
\[
 (0.495-0.245\cdot1.99-0.01\cdot0.828)d=-0.00083d\le0.
\]
This proves~\eqref{eq:small} after conditioning. For~\eqref{eq:large}
omit the first factor of~\eqref{eq:generating}. If
\(0.05<d\le0.95\), then \(2d(1-d)\ge0.095\), so the second factor is
at most \(\exp(-0.245\cdot0.095m)\). If \(d>0.95\), the third factor
is at most \((1-0.95\cdot0.828)^{0.01m}<\exp(-0.015m)\).
The other factor in either case is at most one.
\end{proof}

\begin{lemma}\label{lem:high}
For each nonzero control difference \(k\), with its associated \(p,s\),
\begin{equation}\label{eq:high}
 \E\frac{\fnorm{M_k-R_k}^2}{\fnorm I^2}
 \le (1.01)^2\left[(N+1)^2\,2^{-g(p)s}
                    +(N+1)\exp(-0.015m)\right].
\end{equation}
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:orth} conditionally on the two permutations to
the terms with \(Y_e+Y'_f>s\). For each pair \(e,f\), we must bound
\[
 \E_{\pi,\pi'}\big[|\eta_e|^2|\eta'_f|^2
                          \one_{Y_e+Y'_f>s}\big].
\]
If both original relative weights are at most \(0.05\), use
\(\one_{Y_e+Y'_f>s}\le\lambda_p^{Y_e+Y'_f-s}\).
Independence of the two permutations and~\eqref{eq:small} bound the
display by \((N+1)^2\lambda_p^{-s}\).
If either relative weight exceeds \(0.05\), drop the indicator and the
other squared factor and use~\eqref{eq:large} on that word. Summing
the two bounds with weights \(|\alpha_e|^2|\alpha_f|^2\) costs at most
\((\sum_e|\alpha_e|^2)^2\le(1.01)^2\).
After averaging over the signs, the product estimate uses independence
of the two permutations. Within each word the positions may be
dependent, as accounted for by conditioning in Lemma~\ref{lem:sampling}.
\end{proof}

\section{Choosing the code and passing to arbitrary lengths}\label{sec:code}

\subsection{One code for both estimates}
Increasing \(s\) raises the bound on the spectral value of \(R_k\)
in~\eqref{eq:low} and lowers the first term of the error bound
in~\eqref{eq:high}. Its second term is independent of \(s\) and
will be summed directly. For \(k\ne0\) with \(p=\wt(kG)/L>0\), we
equate the two exponents that depend on \(s\). This gives
\begin{equation}\label{eq:balance}
 s=s(p)=\frac{A_0pm}{B_0+g(p)},\qquad
 F(p)=\frac{A_0p}{1+B_0/g(p)},\qquad F(0)=0 .
\end{equation}
Indeed, \(-A_0pm+B_0s=-g(p)s=-mF(p)\).
There is no rounding loss because \(Y_e+Y'_f\le s\) uses a real
threshold and~\eqref{eq:labelcount} already accounts for its floor.

When \(p\) is small, the common decay rate \(F(p)\) is small as well.
A random linear code compensates for this because words of small
relative weight are rare. Write
\(H_2(p)=-p\log p-(1-p)\log(1-p)\), with \(0\log0=0\).
For each relative weight \(p\), the next proof adds the exponent from
the binomial probability to the decay rate \(F(p)\). The sum exceeds
the chosen control rate \(\rho\) uniformly in \(p\). More precisely,
\begin{equation}\label{eq:gap}
  \frac{1-H_2(p)}{19}+F(p)>0.01838\qquad(0\le p\le1).
\end{equation}
Section~\ref{sec:certificate} proves it by an explicit polynomial bound.

\begin{proposition}\label{prop:special}
For all sufficiently large \(m\) as in~\eqref{eq:parameters}, every
\(\psi\) satisfying~\eqref{eq:good} obeys
\[
 \log\chi(\psi)\ge \frac{11}{39}h-\frac{W}{2(1+x)}.
\]
The threshold for \(m\) is independent of both \(\psi\) and its rank.
\end{proposition}

\begin{proof}
\emph{Choosing the code.}
First draw \(G\) with independent uniform binary entries, without
conditioning on its rank. For each \(k\ne0\), its dot products with
the \(L\) columns are independent fair bits. Thus \(\wt(kG)\) has
the binomial distribution with parameters \(L,1/2\). For \(p=j/L\),
the bound \(\binom Lj\le2^{L H_2(p)}\) follows from
\(\binom Lj p^j(1-p)^{L-j}\le1\), with the endpoints treated directly.
Since \(L=m/19\), the expected contribution of all differences of
weight \(j\) is bounded by
\[
 (2^h-1)\,\underbrace{2^{-L}\binom Lj}_{\prob_G\{\wt(kG)=j\}}
 \,2^{-mF(p)}
 \le 2^{h-m[(1-H_2(p))/19+F(p)]}.
\]
This calculation uses only the distribution for each \(k\ne0\).
It requires no independence between codewords. Summing over the
\(L+1\) weights and applying~\eqref{eq:gap} gives
\begin{align}
 \E_G\sum_{k\ne0}2^{-mF(\wt(kG)/L)}
 &=(2^h-1)\sum_{j=0}^L2^{-L}\binom Lj\,2^{-mF(j/L)}
 \notag\\
 &\le (L+1)\,2^{h-0.01838m}
 \le (L+1)\,2^{-0.00002m}=:\beta_m .
 \label{eq:codesum}
\end{align}
Here \(L=m/19\) and \(h\le0.01836m\). Choose a matrix with sum at most
\(\beta_m\). For large \(m\), \(\beta_m<1\). A nonzero \(k\) in the
left kernel would contribute one, so this matrix has full row rank.
The choice of \(G\) depends only on the length. We use the same
matrix in both copies for every input at that length.

\emph{Bounding the correction.}
For this \(G\), put \(R=\sum_{k\ne0}R_k\) with the thresholds
in~\eqref{eq:balance}. For every pair of permutations and signs,
Lemma~\ref{lem:low}
and~\eqref{eq:subadd} give
\[
 \sup_H\frac{\Phi_{H,S}(R)}{\Phi_{H,S}(I)}
 \le \sum_{k\ne0}2^{-mF(\wt(kG)/L)}\le\beta_m .
\]
For the norm estimate, the summands in
\[
 M-R-I=(M_0-I)+\sum_{k\ne0}(M_k-R_k)
\]
are orthogonal by control support. Summing~\eqref{eq:high} and
using~\eqref{eq:zero} therefore yields
\begin{equation}\label{eq:finalerr}
 \E\frac{\fnorm{M-R-I}^2}{\fnorm I^2}
 \le 0.0201+(1.01)^2
 \left[(N+1)^2\beta_m+(N+1)2^h\exp(-0.015m)\right].
\end{equation}
The first term inside brackets tends to zero by~\eqref{eq:codesum}.
For the second,
\(2^h\exp(-0.015m)\le\exp[-(0.015-\rho\ln2)m]\)
and \(\rho\ln2<0.015\). Hence for all sufficiently large \(m\),
the right side of~\eqref{eq:finalerr} is less than \(1/4\) and
\(\beta_m\le1/4\). Choose permutations and signs for which the squared
relative error is no larger than its expectation. This gives the
first condition in~\eqref{eq:goal}. The second holds for every
such choice by the bound on \(R\). Lemma~\ref{lem:source} applies
to the matrices in~\eqref{eq:V}, so Lemma~\ref{lem:comparison} now
gives~\eqref{eq:rank}. All length requirements depend only on the
constants in~\eqref{eq:parameters} and~\eqref{eq:good}.
\end{proof}

\subsection{Removing the restrictions on fidelity and length}
Proposition~\ref{prop:special} applies at high fidelity and only to
lengths divisible by \(5700\). Tensor powers can enforce divisibility,
but they can also drive the fidelity toward zero. We first show that
passing from fidelity \(f>0\) to the input required by the proposition
increases the rank by a factor of at most \(101/f\). This dependence
on \(f\) will allow us to take tensor powers.

\begin{lemma}[Clifford averaging]\label{lem:amplify}
For every \(N\) and every nonzero \(v\) with \(f=\fid_N(v)>0\),
there is a vector \(\psi\) satisfying the coefficient conditions
in~\eqref{eq:good} with \(\chi(\psi)\le101\chi(v)/f\).
\end{lemma}

\begin{proof}
Scale \(v\) so its \(\theta_N\) coefficient is one. This leaves its
rank and fidelity unchanged. Write \(v=\theta_N+v_\perp\), where
\(\nrm{v_\perp}_2^2=f^{-1}-1\). Since every nonzero binary character
has mean zero, \(\E_b J^b v_\perp=0\).
For \(K=\lceil100/f\rceil\), take \(K\) independent uniform choices
\(b_1,\ldots,b_K\) and let \(\psi=K^{-1}\sum_{i=1}^K J^{b_i}v\).
Its \(\theta_N\) coefficient is one for every choice. By independence,
the cross terms in the expected squared length of the remainder vanish,
so
\[
 \E\nrm{\psi-\theta_N}_2^2
 =\frac{1}{K^2}\sum_{i=1}^K\E\nrm{J^{b_i}v_\perp}_2^2
 =\frac{f^{-1}-1}{K}\le0.01 .
\]
Some realization has squared error at most \(0.01\). Every image has rank
\(\chi(v)\), so \(\chi(\psi)\le K\chi(v)\le101\chi(v)/f\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let \(N\) be a sufficiently large multiple of \(5700\) and set \(m=2N/3\).
Take a nonzero \(N\)-qubit vector \(v\) with \(f=\fid_N(v)>0\) and
\(r=\chi(v)\). Lemma~\ref{lem:amplify} and Proposition~\ref{prop:special}
bound \(\log\chi(\psi)\) from above and below, respectively. Thus
\begin{align}
 \log(r/f)
 &\ge \frac{11}{39}\lfloor\rho m\rfloor
    -\frac{W}{2(1+x)}-\log101 \notag\\
 &\ge \rate N-C_0,\qquad
 C_0=\frac{11}{39}+\frac{W}{2(1+x)}+\log101 ,
 \label{eq:uniform}
\end{align}
where
\[
 \rate=\frac{11}{39}\cdot\frac23\cdot\frac{459}{25000}
       =\frac{561}{162500}.
\]
The first factor in \(\rate\) comes from the geometric comparison,
the second from the fraction of qubits retained, and the third from
the number of controls per retained qubit before rounding.
Both \(C_0\) and the threshold for \(N\) are independent of \(f\).
We can therefore apply~\eqref{eq:uniform} even when the input
fidelity decreases exponentially with the length.

Fix any \(n\ge1\) and any \(v\ne0\) on \(n\) qubits, with
\(r=\chi(v)\) and \(f=\fid_n(v)\). If \(f=0\), the claim is immediate.
Otherwise take \(t\) through positive multiples of \(5700\). Then
\(N=nt\) is admissible. Tensoring a decomposition gives
\(\chi(v^{\otimes t})\le r^t\) since a tensor product of stabilizer
states is a stabilizer state. Squared fidelity is multiplicative,
so \(\fid_{nt}(v^{\otimes t})=f^t\). Consequently~\eqref{eq:uniform}
gives
\[
 t\log(r/f)\ge
 \log\!\left(\frac{\chi(v^{\otimes t})}{f^t}\right)
 \ge \rate nt-C_0 .
\]
Divide by \(t\) and let \(t\to\infty\). This proves~\eqref{eq:main},
and the projection argument in Section~\ref{sec:intro}
proves~\eqref{eq:approx}.
\end{proof}

\section{A certificate for the exponent}\label{sec:certificate}

The code argument requires the left side of~\eqref{eq:gap} to exceed
the control rate \(\rho=0.01836\) for every relative weight.
We prove the slightly stronger threshold \(0.01838\) by enclosing
the constants in rational intervals and reducing the remaining
inequality to positivity of a cubic polynomial.

\subsection{Elementary bounds}
For \(a\ge1\), set \(v_a=(a-1)/(a+1)\) and
\(L_J(a)=2\sum_{j=0}^{J-1}v_a^{2j+1}/(2j+1)\).
Integrating the geometric series for \(2/(1-v^2)\) from zero to \(v_a\)
gives the rational enclosures
\begin{equation}\label{eq:logs}
 L_J(a)\le\ln a\le U_J(a):=
 L_J(a)+\frac{2v_a^{2J+1}}{(2J+1)(1-v_a^2)} .
\end{equation}
For the upper bound replace the denominator of each remaining term
by \(2J+1\) and sum the geometric tail. The following endpoints are
deliberately rounded outwards. For the logarithms use \(J=256\)
in~\eqref{eq:logs}. For the square roots, compare squares of positive endpoints.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & Lower bound & Upper bound\\
\midrule
\(\ln 2\)                    & \(0.69314718\) & \(0.69314719\)\\
\(\ln(26/25)\)               & \(0.03922071\) & \(0.03922072\)\\
\(\ln 25\)                   & \(3.21887582\) & \(3.21887583\)\\
\(\sqrt{1-x^2}\)             & \(0.82849260\) & \(0.82849261\)\\
\(\sqrt{1-2xz+z^2}\)         & \(0.85229103\) & \(0.85229104\)\\
\bottomrule
\end{tabular}
\end{center}
In particular, since \(x=0.56,\ z=0.36\), the lower and upper bounds
needed in~\eqref{eq:AB} are
\begin{align*}
 A_0&\ge
 \frac{(36/19)(1-0.85229104)
     -0.72(0.03922072/0.69314718)}
      {2(0.56+0.82849261)}>0.0861,\\
 B_0&\le
 \frac{0.72(3.21887583/0.69314718)}
      {2(0.56+0.82849260)}<1.205 .
\end{align*}
For completeness, \(1-0.95\cdot0.828=0.2134\), and
\(L_{256}(1/0.2134)>1.5\), proving the last exponential bound in
Lemma~\ref{lem:sampling}. We also have
\(0.01836\cdot0.69314719<0.015\).

\subsection{A uniform bound over all relative weights}
To bound \(F(p)=A_0p/(1+B_0/g(p))\) from below, we need an upper
bound on \(1/g(p)\). A tangent line suffices because this reciprocal
is concave. To prove concavity, set \(l=0.495\) and write, for \(p>0\),
\[
 \frac{1}{g(p)}=\frac{\ln 2}{l}
      \int_0^1p^t(p+l)^{1-t}\,dt .
\]
Indeed the integral equals \(l/\ln((p+l)/p)\). For
\(f_t(p)=p^t(p+l)^{1-t}\), logarithmic differentiation yields
\[
 \frac{f_t''(p)}{f_t(p)}
  =\left(\frac{t}{p}+\frac{1-t}{p+l}\right)^2
    -\frac{t}{p^2}-\frac{1-t}{(p+l)^2}
  =-\frac{t(1-t)l^2}{p^2(p+l)^2}\le0.
\]
Thus \(1/g\) is concave. Since \(g(l)=1\) and
\(g'(p)=-l/((\ln2)p(p+l))\), the tangent line at \(l\) gives
\begin{equation}\label{eq:tangent}
 \frac1{g(p)}
 \le 1-\frac1{2\ln2}+\frac{p}{0.99\ln2}
 \le 0.279+1.458p.
\end{equation}
The binary entropy satisfies
\((1-H_2)''(p)=1/((\ln2)p(1-p))\ge4/\ln2\) in the open interval.
Since both \(1-H_2\) and its derivative vanish at \(1/2\),
\[
 1-H_2(p)\ge \frac2{\ln2}(p-1/2)^2\ge2.88(p-1/2)^2 .
\]
By~\eqref{eq:balance} and~\eqref{eq:tangent}, it suffices to show
\begin{equation}\label{eq:minorant}
 \frac{2.88}{19}(p-0.5)^2+
 \frac{0.0861p}{1.336195+1.75689p}>0.01838 .
\end{equation}
Indeed the denominator equals \(1+1.205(0.279+1.458p)\).
Continuity covers \(p=0,1\).

Set \(a=2.88/19,\ b=1.336195,\ d=1.75689,\ p_0=0.41\),
\(t_0=p_0-0.5\), and \(v=p-p_0\). Subtract \(0.01838\) from the left
side of~\eqref{eq:minorant} and multiply by \(b+dp>0\). The resulting
polynomial \(\sum_{j=0}^3 a_jv^j\) has coefficients
\begin{align*}
 a_0&=(b+dp_0)(at_0^2-0.01838)+0.0861p_0,\\
 a_1&=d(at_0^2-0.01838)+2at_0(b+dp_0)+0.0861,\\
 a_2&=a(b+dp_0+2dt_0),\qquad a_3=ad.
\end{align*}
Rational substitution gives
\(a_0>0.000027,\ |a_1|<0.000146,\ a_3>0\), and
\(a_2-0.41a_3>0.15\). Since \(v\ge-0.41\), the polynomial exceeds
\[
 0.000027-0.000146|v|+0.15v^2
 \ge 0.000027-\frac{(0.000146)^2}{4\cdot0.15}>0.
\]
This proves~\eqref{eq:minorant} and hence~\eqref{eq:gap}. The difference
between the certified threshold \(0.01838\) and the chosen rate
\(0.01836\) is \(1/50000\).

\section{Comparison with the sampling exponent}\label{sec:limits}

How much of the gap to the sampling upper bound could we close by
choosing a different geometry? Even for ideal inputs, the step that
bounds the correction by a sum over individual control differences
limits the exponent obtainable from this argument.

\subsection{The cost of bounding each control difference separately}
Keep the reflected triangles but allow \(0<x<1\) and set
\(y=\sqrt{1-x^2}\). Consider the ideal input, before allowing any
approximation error. In~\eqref{eq:M} only \(e=f=0\) contributes.
For a control difference \(k\), write \(w_k\) for the number of data
pairs swapped. Each swap replaces two wires of length two by two
wires of length \(2y\). The control permutation is local on one
end of the control bundle. Up to local permutations of factors, this
block is a product of wires. Its spectral cost is therefore
\[
 H(M_k)=2h+4(q-w_k)+4y w_k=w(I)-4(1-y)w_k .
\]
Dividing \(\Phi_{H,S}(M_k)\) by \(\Phi_{H,S}(I)\) gives
\(2^{-4(1-y)w_k/W}\) for every \(H\).

For each coordinate, its swap indicator is a binary linear function
of \(k\), so it is either zero throughout or one on half of the
differences. In particular \(2^{-h}\sum_k w_k\le q/2\).
Convexity of \(t\mapsto 2^{-4(1-y)t/W}\) gives
\[
 \sum_k 2^{-4(1-y)w_k/W}\ge 2^{h-2(1-y)q/W}.
\]
For ideal inputs, \(R_k=M_k\) for every \(k\ne0\).
To prove the second inequality in~\eqref{eq:goal} by summing these
relative spectral values, we would need the sum over \(k\ne0\) to be
at most \(1/4\). Even the weaker requirement that it be less than one
forces the sum including \(k=0\) to be less than two. Hence
\(h<2(1-y)q/W+1\). The coefficient of \(h\) in~\eqref{eq:rank} is
\((1-x)/(1+x)\). The asymptotic exponent per data pair available
from this estimate is therefore at most
\[
 B(x)=\frac{1-x}{1+x}\frac{2(1-y)}W
     =\frac{(1-x)(1-y)}{(1+x)(x+y)}<\frac1{27}.
\]
For the last inequality put \(x=2v(1+v)/(1+2v+2v^2)\), which runs
over \((0,1)\) as \(v\) runs over \((0,\infty)\). Then
\(y=(1+2v)/(1+2v+2v^2)\). Substituting gives
\((1-x)/(1+x)=1/(1+2v)^2\) and
\((1-y)/(x+y)=2v^2/(1+4v+2v^2)\), hence
\[
 B(x)=\frac{2}{v^{-2}+8v^{-1}+22+24v+8v^2}.
\]
Pairing \(v^{-2}\) with \(8v^2\) and \(8v^{-1}\) with \(24v\)
bounds the denominator below by \(22+4\sqrt2+16\sqrt3>54\).
Even ignoring the discarded qubits, the present encoding uses
\(19q/9>2q\) input qubits. Thus bounding the ideal differences
separately, with this encoding and the source estimate above, yields
an exponent below \(1/54\) per input qubit. This calculation places
no upper bound on the true stabilizer rank exponent.

\subsection{A direct upper bound for positive error}
Let \(\alpha=\pi/8\), \(\ket{+i}=(\ket0+i\ket1)/\sqrt2\), and set
\(s_0=e^{i\alpha}\ket+\), \(s_1=e^{-i\alpha}\ket{+i}\).
Expanding the two coordinates shows
\[
 \ket T=\frac{s_0+s_1}{2\cos\alpha}.
\]
For a uniform binary string \(b\) of length \(n\), the random vector
\(Z_b=(\cos\alpha)^{-n}\bigotimes_{i=1}^n s_{b_i}\)
has expectation \(\theta_n\) and squared norm \((\cos\alpha)^{-2n}\).
Let \(\widehat\theta=r^{-1}\sum_{j=1}^r Z^{(j)}\) be the mean of \(r\)
independent copies of \(Z_b\). The centered cross terms vanish, so
\[
 \E\nrm{\widehat\theta-\theta_n}_2^2
 =\frac1r\E\nrm{Z_b-\theta_n}_2^2
 =\frac{\E\nrm{Z_b}_2^2-\nrm{\theta_n}_2^2}{r}
 =\frac{(\cos\alpha)^{-2n}-1}{r}.
\]
Some sample mean achieves at most this squared error. It has rank at
most \(r\) because each sample is proportional to a stabilizer state.
Thus for \(0<\eps<1\) we recover the
exponential rate of~\cite{BG},
\[
 \chi_\eps(\theta_n)\le
 \left\lceil\eps^{-2}\big((\cos\alpha)^{-2n}-1\big)\right\rceil .
\]
For fixed positive error below one, the bounds in this paper leave
the interval between \(561/162500\) and
\(-\log\cos^2(\pi/8)=0.2284466968\ldots\) open.

\end{document}